\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}

\DeclareMathOperator{\E}{\mathbb{E}}

\title{M\"obius tests at any subpower level do not force primes}
\author{Joshua Kovacich}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In Bombieri's asymptotic sieve, consider bounded sequences $0\le a_n\le2$ with level of distribution $x^\nu$ for every $\nu<1$. Reichardt showed that M\"obius cancellation in the progressions $0\bmod d$ for all $d\le x^\alpha$, with any fixed $\alpha>0$, forces the expected number of primes. Reichardt also asked whether some threshold below every fixed power works for all such sequences at once. We show that none does. For every function $u_0(x)\to\infty$ there is a sequence $a_n\in\{0,2\}$ that vanishes at every prime, has level of distribution $x^\nu$ for every $\nu<1$, and has M\"obius cancellation with savings of any power of $\log x$ for all $d\le x^{1/u_0(x)}$. Both estimates carry divisor weights and hold uniformly over intervals. The construction localises Selberg's weight $1+\lambda(n)$ by a Chebyshev polynomial in the number of prime factors taken from a band just above the M\"obius level. The implied constants in the level of distribution depend on $u_0$.
\end{abstract}

\section{The question}

We use Ford's normalisation \cite{F}, as in Reichardt \cite{R}. Let $a_n\ge0$ and $A_d(x)=\sum_{n\le x,\,d\mid n}a_n$.
\begin{itemize}
\item $R(\nu)$: $\sum_{d\le x^\nu}|A_d(x)-x/d|\ll_{\nu,B}x(\log x)^{-B}$ for every $B>0$.
\item $H(D,\eta)$, Hooley's condition: $\sum_{d\le D}\bigl|\sum_{n\le x,\,d\mid n}\mu(n)a_n\bigr|\le\eta(x)$ for all large $x$.
\item $S_1(x)=\sum_{n\le x}a_n\Lambda(n)$.
\end{itemize}

\paragraph{Proposition B} (\cite[p.~5]{R}). If $0\le a_n\le2$, $R(\nu)$ holds for every $\nu<1$, and $H(x^\alpha,\eta)$ holds for one fixed $\alpha\in(0,1)$ with $\eta=o(x/\log x)$, then $S_1(x)\sim x$.

\paragraph{Proposition B$'$} (\cite[p.~8]{R}). For each such $(a_n)$ without $H$ there is a function $u_a(x)\to\infty$, \emph{depending on $(a_n)$}, such that $H(x^{1/u(x)},o(x/\log x))$ for some $u\le u_a$ already gives $S_1(x)\sim x$. Reichardt then states that it is not known whether a sequence-independent threshold exists.

\paragraph{Remark 2} (\cite[p.~8]{R}, marked heuristic) places the lower side at $u\approx\log\log x/(\log\log\log x)^{1-\kappa}$, from Theorem A$''$ of \cite{R}, and leaves open whether the two sides meet.

\medskip
The weight of the sequences below sits on composite numbers. The result concerns this auxiliary sieve question only, and it says nothing for or against the twin prime conjecture.

\section{Result}

Throughout, $\lambda(n)=(-1)^{\Omega(n)}$, $\tau$ is the divisor function and $J$ runs over intervals.

\begin{theorem}\label{thm:main}
Let $E(x)\ge1$ satisfy $\log E(x)=o(\log x)$. There is a sequence $(a_n)$, depending on $E$, with the following properties.
\begin{enumerate}
\item $a_n\in\{0,2\}$ for every $n$, and $a_p=0$ for \textbf{every} prime $p$.
\item For every fixed $\nu\in(0,1)$ and $A,B>0$,
\[\sum_{q\le x^\nu}\tau(q)^B\max_{J\subset[1,x]}\Bigl|\sum_{n\in J,\ q\mid n}(a_n-1)\Bigr|\ll_{\nu,A,B,E}x(\log x)^{-A}.\]
\item For every fixed $A,B>0$,
\[\sum_{q\le E(x)}\tau(q)^B\max_{J\subset[1,x]}\Bigl|\sum_{n\in J,\ q\mid n}\mu(n)a_n\Bigr|\ll_{A,B,E}x(\log x)^{-A}.\]
\end{enumerate}
Consequently $S_1(x)=O(\sqrt x)$, since only proper prime powers contribute.
\end{theorem}

\begin{remark*}[Quantifiers]
The order is: first $E$, then one sequence $a=a^{(E)}$, then every fixed $\nu<1$, $A$, $B$. The theorem does \textbf{not} give one sequence that works for every subpower level at once. Proposition B$'$ shows that no such sequence can exist.
\end{remark*}

\begin{corollary}[No sequence-independent threshold]\label{cor:main}
Let $u_0(x)\to\infty$ be any function. Some sequence with $0\le a_n\le2$ satisfies $R(\nu)$ for every $\nu<1$ and $H\bigl(x^{1/u_0(x)},O_A(x(\log x)^{-A})\bigr)$, yet $S_1(x)=O(\sqrt x)$.
\end{corollary}

\begin{proof}
Take $E=x^{1/u_0}$. Then $\log E=o(\log x)$. Taking $J=[1,x]$ in parts 2 and 3 of Theorem~\ref{thm:main}, and using $\tau(q)^B\ge1$, gives $R(\nu)$ and $H$, because $|\lfloor x/q\rfloor-x/q|\le1$ costs only $x^\nu$ in total.
\end{proof}

Proposition B and Corollary~\ref{cor:main} together show that, among bounded sequences with $R(\nu)$ for every $\nu<1$, the sequence-independent dividing line is between bounded $u$ (a fixed power $x^\alpha$ forces primes) and \textbf{any} $u(x)\to\infty$ (it does not). A $u$ that is unbounded but has $\liminf u<\infty$ is not covered: the argument for Proposition B works at each $x$ separately, so it still forces $S_1(x)\sim x$ along a subsequence. This answers, in Reichardt's setting, the question left after Proposition B$'$. It also takes the lower side of Remark 2 past every $u\to\infty$, so there is no gap left for an upper side independent of the sequence, \textbf{provided the implied constants in $R(\nu)$ may vary with the sequence}. In Corollary~\ref{cor:main} they depend on $u_0$, through how large $X$ must be in Section~\ref{sec:proof}. A threshold that depends only on fixed rates in $R(\nu)$, the setting of the heuristic in Remark 2, is not excluded here. Proposition B$'$ is consistent with all of this: the sequence of Corollary~\ref{cor:main} must have $u_a(x)<u_0(x)$ infinitely often.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Fix $E$. Let $X$ run over large powers of two and build $a$ on each block $(X,2X]$.

\subsection{The band and the Chebyshev kernel}

Put
\[Y=\max\Bigl\{e^{\sqrt{\log X}},\ \sup_{X\le t\le 4X^2}E(t)\Bigr\},\qquad \mathcal P=\{p:\ Y<p\le Y^4\},\qquad M=\Bigl\lceil\frac{\log 2X}{\log Y}\Bigr\rceil .\]
Since $\log E(t)=o(\log t)$, we have $Y=X^{o(1)}$ and $M\to\infty$. Write $N(n)$ for the number of distinct primes of $\mathcal P$ dividing $n$, so $0\le N(n)\le M$ for $n\le2X$.

Let $k=\lceil\sqrt{8M}\rceil$ and
\[G(t)=\frac{M}{2k^2t}\Bigl(1-T_k\bigl(1-\tfrac{2t}{M}\bigr)\Bigr),\qquad G(0)=1,\]
where $T_k$ is the Chebyshev polynomial of degree $k$.

\emph{Degree.} $T_k(1-s)=1-k^2s+O(s^2)$ because $T_k'(1)=k^2$. So the bracket vanishes at $t=0$ to first order, and $G$ is a polynomial of degree exactly $k-1$, with $G(0)=1$.

\emph{Range.} For $1\le t\le M$ we have $1-2t/M\in[-1,1)$, so $0\le1-T_k\le2$, and $k^2\ge8M$ gives
\begin{equation}\label{eq:range}
0\le G(t)\le\frac{M}{k^2t}\le\frac1{8t}\le\frac18.
\end{equation}

\emph{Values off the range.} $|G|\le1$ on $\{0,\dots,M\}$ and $k-1\le M$ for large $M$. So for $j\le k-1$, $|\Delta^jG(0)|=\bigl|\sum_i(-1)^{j-i}\binom jiG(i)\bigr|\le2^j$, and $\Delta^jG(0)=0$ for $j\ge k$. Newton's expansion $G(t)=\sum_j\Delta^jG(0)\binom tj$ then gives $|G(t)|\le3^t$ at \textbf{every} integer $t\ge0$.

\subsection{Independent tail and centering}

Let $N_*=\sum_{p\in\mathcal P}\xi_p$ with independent $\xi_p\sim\mathrm{Bernoulli}(b_p)$ and $b_p=1/(p+1)$, the density of $p$-divisibility among squarefree integers. Mertens' theorem gives $\sum_{p\in\mathcal P}b_p=\log4+o(1)$ and $\Pr(N_*=0)=\tfrac14+o(1)$.

\emph{Tail.} $N_*$ can exceed $M$. Using $|G(t)|\le3^t$,
\[\E\bigl(|G(N_*)|\,1_{N_*>M}\bigr)\le2^{-M}\,\E\,6^{N_*}=2^{-M}\prod_{p\in\mathcal P}(1+5b_p)\le2^{-M}e^{5\log4+o(1)}=O(2^{-M}).\]

Let $c=\E G(N_*)$. By \eqref{eq:range} and the tail bound, $\tfrac14-o(1)\le c\le\tfrac14+\tfrac18\cdot\tfrac34+o(1)=\tfrac{11}{32}+o(1)$. All the proof needs is $c<\tfrac12$. Put $P=(G-c)/(1-c)$. Then
\begin{equation}\label{eq:P}
P(0)=1,\qquad |P(t)|\le1\ \ (t\in\{0,\dots,M\}),\qquad \E P(N_*)=0.
\end{equation}
The middle bound uses $-c/(1-c)\ge-1$, which is exactly $c\le\frac12$.

\subsection{Short expansion}

For squarefree $r$ composed of primes of $\mathcal P$ with $\omega(r)\le k-1$ put $h_r=\Delta^{\omega(r)}P(0)$, including $h_1=1$. Put $h_r=0$ otherwise. Since $\binom{N(n)}j$ counts $j$-sets of band primes dividing $n$, and $\deg P=k-1$,
\begin{equation}\label{eq:expansion}
P(N(n))=\sum_{r\mid n}h_r,\qquad |h_r|\le2^{\omega(r)}=\tau(r),\qquad h_r\ne0\Rightarrow r\le R:=Y^{4(k-1)}.
\end{equation}
The same expansion applied to $N_*$ gives the exact centering identity
\begin{equation}\label{eq:centering}
\sum_rh_r\prod_{p\mid r}b_p=\E P(N_*)=0.
\end{equation}
Since $k\asymp\sqrt M$, $\log R\ll\sqrt{\log X\cdot\log Y}=o(\log X)$, so $R=X^{o(1)}$. This is why the degree is $\asymp\sqrt M$ and not $M$.

\subsection{The sequence before rounding}

On the block let $a^0_n=1+\lambda(n)P(N(n))\in[0,2]$. A prime $n\in(X,2X]$ has $n>Y^4$ for large $X$, so $N(n)=0$, $\lambda(n)=-1$ and $a^0_n=0$. On the finitely many initial blocks where any of the ``large $X$'' conditions fail, set $a^0_n=0$.

\subsection{Ordinary tests}

Fix $\gamma<1$, $q\le X^\gamma$, and an interval $J\subset(X,2X]$. Complete multiplicativity of $\lambda$ gives
\[\sum_{n\in J,\ q\mid n}(a^0_n-1)=\sum_rh_r\,\lambda([q,r])\sum_{m:\ [q,r]m\in J}\lambda(m).\]
Here $[q,r]\le X^{\gamma+o(1)}$, so the inner sum runs over an interval in $[1,2X/[q,r]]$ whose length is a fixed power of $X$. The bound $\sum_{m\in I}\lambda(m)\ll_Dz(\log z)^{-D}$ for intervals $I\subset[1,z]$ follows from the same bound for $\mu$ via $\lambda(n)=\sum_{j^2\mid n}\mu(n/j^2)$: split at $j=z^{1/4}$, and the tail is $O(z^{3/4})$. The pairs $(q,r)$ with $[q,r]=l$ number at most $\tau(l)^2$, and $\tau(q)^B\tau(r)\le\tau(l)^{B+1}$. So the weighted total over the block is
\[\ll_{\gamma,D}X(\log X)^{-D}\sum_{l\le X}\frac{\tau(l)^{B+3}}{l}\ll X(\log X)^{-D+O_B(1)}.\]

\subsection{M\"obius tests}

Let $q\le Y$. Then $a^0_n\mu(n)=\mu(n)+\mu(n)^2P(N(n))$, since $\mu\lambda=\mu^2$.

\emph{The term $\mu(n)$.} This is zero unless $q$ is squarefree. For squarefree $q$, $\mu\cdot1_{(\cdot,q)=1}=\mu*1_{q^\infty}$ gives
\[\sum_{n\in J,\ q\mid n}\mu(n)=\mu(q)\sum_{j\mid q^\infty}\ \sum_{m:\ qjm\in J}\mu(m).\]
For $j\le X^{1/4}$ use the summatory bound; $\sum_{j\mid q^\infty}1/j=q/\phi(q)$. For $j>X^{1/4}$, bound each inner sum by $X/(qj)+1$. Rankin's trick gives $\sum_{j\mid q^\infty,\,j>X^{1/4}}1/j\le X^{-1/8}\prod_{p\mid q}(1-p^{-1/2})^{-1}=X^{-1/8+o(1)}$. The ``$+1$'' terms number at most $(\log_2 2X)^{\omega(q)}=X^{o(1)}$.

\emph{The band term.} Primes of $\mathcal P$ exceed $Y\ge q$, so $(q,r)=1$ and
\[\sum_{n\in J,\ q\mid n}\mu(n)^2P(N(n))=\sum_rh_r\sum_{n\in J,\ qr\mid n}\mu(n)^2.\]
For squarefree $l\le X$ write $n=lb$ with $(b,l)=1$ and $\mu(b)^2=\sum_{j^2\mid b,\,(j,l)=1}\mu(j)$. This gives
\begin{equation}\label{eq:squarefree}
\sum_{n\in J,\ l\mid n}\mu(n)^2=\frac{|J|}{\zeta(2)}\prod_{p\mid l}\frac1{p+1}+O\bigl(\tau(l)\sqrt{X/l}\bigr).
\end{equation}
The local factor works out as $\frac1l\cdot\frac{\phi(l)}l\prod_{p\mid l}(1-p^{-2})^{-1}=\prod_{p\mid l}\frac1{p+1}$. With $l=qr$, the main terms cancel \textbf{exactly} by \eqref{eq:centering}, because $b_p=1/(p+1)$ is the same local factor. The error totals at most $\sum_{q\le Y}\tau(q)^B\sum_{r\le R}\tau(r)\tau(qr)\sqrt X=X^{1/2+o(1)}$.

\subsection{Dyadic endpoints}

Split $J\subset[1,x]$ at the block boundaries; each piece is an interval inside one block.

\emph{Ordinary tests.} Take $\nu<\gamma<1$. Blocks with $X\ge x^{\nu/\gamma}$ have $q\le x^\nu\le X^\gamma$, and there $\log X\asymp\log x$, so their bounds add up to $x(\log x)^{-A}$. The range $n\le2x^{\nu/\gamma}$ costs at most $\sum_{q\le x^\nu}\tau(q)^B(4x^{\nu/\gamma}/q+2)=x^{\nu/\gamma+o(1)}$.

\emph{M\"obius tests.} Use the blocks with $X\ge\sqrt x$, including a final partial block. For these $x\in[X,4X^2]$, hence $E(x)\le Y(X)$ and the hypothesis $q\le Y$ of the previous subsection holds. The range $n\le2\sqrt x$ costs $x^{1/2+o(1)}$.

\subsection{Simultaneous rounding}

Choose $a_n\in\{0,2\}$ independently with $\Pr(a_n=2)=a^0_n/2$. Then $a_p=0$ surely, because $a^0_p=0$ at \textbf{every} prime, including the initial blocks. For integer $x$, an interval $J\subset[1,x]$ with integer endpoints and $q\le x$, each of the sums $\Sigma=\sum_{n\in J,\,q\mid n}(a_n-a^0_n)$ and $\Sigma=\sum_{n\in J,\,q\mid n}\mu(n)(a_n-a^0_n)$ has at most $2x/q$ independent, centred terms bounded by $2$. Hoeffding's inequality gives
\[\Pr\Bigl(|\Sigma|>C\sqrt{x/q}\,\log 2x\Bigr)\le2e^{-c_0C^2\log^2x}.\]
There are $O(x^3)$ events for each $x$, and $\sum_xx^3e^{-c_0C^2\log^2x}<\infty$. By Borel--Cantelli, almost surely all of these events hold for all large $x$ at once. Real $x$ reduce to integers. Weighted by $\tau(q)^B$, rounding adds $x^{(1+\nu)/2+o(1)}$ to part 2 and $x^{1/2+o(1)}$ to part 3. Fix one such realisation. \qed

\section{Relation to the literature}

\begin{itemize}
\item Ford \cite[pp.~3--4 of the arXiv version]{F} asked whether $R(\nu)$ and his condition (1.6) force $S_1\sim x$. Reichardt's Theorem A \cite{R} answers this negatively, and Theorem A$''$ reaches the level $x^{1/(7u)}$ with $u\log u/\log\log x\to\infty$. Theorem~\ref{thm:main} replaces that range by any $u\to\infty$ and allows the divisor weight $\tau(q)^B$, at the cost that the sequence depends on $u$. The construction of Theorem A$''$ is a fixed recipe in $u$ too, so this is the same kind of statement.
\item Proposition B of \cite{R} (a fixed $\alpha$ forces primes) is untouched. Corollary~\ref{cor:main} shows that its conclusion cannot be moved to any $u(x)\to\infty$ uniformly in the sequence, which is the best possible complement to Proposition B$'$.
\item \emph{Mechanism.} Selberg's $1+\lambda(n)$ is localised by a polynomial in the band count $N(n)$. Aquila \cite[p.~12]{A} uses a linear weight on one band of primes with the Liouville sign. Here the degree of the polynomial grows like $\sqrt M$, so it equals $1$ at $N=0$ (the primes) and is small elsewhere, while every product $r$ stays below $X^{o(1)}$. The Chebyshev choice is the standard extremal polynomial for that trade-off.
\item Murty and Vatwani \cite{MV} and Tao's notes \cite{T} give the positive side under stronger hypotheses. None of this bears on twin primes.
\end{itemize}

\section{Verification and scope}

\begin{itemize}
\item \emph{Analytic inputs:} classical only, namely $\sum_{m\le z}\mu(m)\ll_Dz(\log z)^{-D}$, Mertens' theorem and Hoeffding's inequality. No hypothesis on zeros of $L$-functions is used.
\item \emph{Finite checks.} A Python script makes exact rational and integer checks of the identities above on small bands ($Y=5$ or $7$): 3740 rational kernel values, 18 exact cancellations and 524688 position and progression identities. These test identities, not asymptotics.
\item \emph{Lean.} A Lean~4 file checks the finite rational algebra only: the recurrence for the kernel, the degree $k-1$, the range bound under the hypothesis that the unscaled mean is at most $\frac12$, and exact centering with long subsets discarded. It does not prove the analytic theorem, and the hypothesis of the range bound is supplied by the tail estimate above, not by Lean. The script and the Lean file are available from the author.
\item The works of Reichardt and Aquila are unrefereed 2026 preprints. The proof of Theorem~\ref{thm:main} does not use them; they are cited only for the question it answers and for comparison.
\end{itemize}

\section*{Use of AI}
The result and its proof were produced with OpenAI's GPT~6.3. Anthropic's Claude wrote up the note from that material, made an independent line-by-line check of the proof against Reichardt's preprint (it found no gap and suggested three wording fixes, which were made), re-ran the finite checks and the Lean file, and converted the note to \LaTeX.

\end{document}